\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=30mm,vmargin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={When Do Poisson–Charlier Polynomials Have Only Integer Zeros?},
 pdfsubject={Orthogonal polynomials and number theory},
 pdfkeywords={Charlier polynomials, integer zeros, Gaussian quadrature, Jacobi matrices},pdflang={en},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\entry}[2]{\item[\hypertarget{ref#1}{\hyperlink{cite#1}{\normalfont[#1]}}] #2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\newcommand{\ad}{https://arxiv.org/pdf/1804.09972v2}
\newcommand{\repo}{https://github.com/CARL-JOSEPH-LEE/poisson-charlier-integer-zeros}
\newcommand{\git}{\repo/blob/31874f34d70bf27465c72e983705a2a2faaaf1ac}
\newcommand{\gold}{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/0dd09ca12ba3e36dbfb385c4532ae1c4c394fbdc/lean/Conjectures/PaperProblems/PoissonCharlierIntegralZeros.lean}
\newcommand{\gcode}[2]{\href{\gold\#L#1}{#2}}
\newcommand{\pcode}[3]{\href{\git/Paper/#1.lean\#L#2}{#3}}
\begin{document}
\pdfbookmark[0]{When Do Poisson–Charlier Polynomials Have Only Integer Zeros?}{title}
\begin{center}
\vspace*{5pt}
{\fontsize{17.28}{21}\selectfont When Do Poisson--Charlier Polynomials\\[2pt]Have Only Integer Zeros?\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{2pt}
\begin{abstract}
We answer a question of Ait-Haddou on the zeros of Poisson--Charlier polynomials. At positive mean, all zeros are integers precisely in degree one at an integral mean and in degree two at a mean \(m(m+1)\) with \(m\) a positive integer. We also classify the nonpositive parameters. A spectral comparison bounds the sums of oppositely ordered zeros. Congruences then force a contradiction to the trace. We further show that in degree \(q\ge3\) at least two zeros are nonintegral at every positive mean. The key is that \(q-1\) zeros determine the parameter. Applications include a strict bound for optimal linear strong stability preserving coefficients and a bound of \(q-2\) on the nullity of the circle restriction at Landau level \(q\). We formalize the classification in Lean~4.
\end{abstract}

\section{The integer-zero question}

For a Poisson random variable \(Y\) of mean \(2\), the formula
\[
             \mathbb E f(Y)=\tfrac23 f(1)+\tfrac13 f(4)
\]
holds for every cubic polynomial. It attains the Gaussian degree of exactness with both nodes in the support of the measure. Could three integer nodes integrate every quintic for some positive mean? More generally, can \(q\) integer nodes integrate through degree \(2q-1\)?

For positive means this is the integer-zero question of Ait-Haddou.\first{1} In his work on optimal step sizes he asked it for all real parameters. Write
\begin{equation}\label{def}
 P_q(X;t)=\sum_{j=0}^q\binom qj(-t)^{q-j}\fall Xj,
 \qquad \fall Xj=\prod_{h=0}^{j-1}(X-h).
\end{equation}
For \(t>0\) these are the monic orthogonal polynomials for the Poisson law of mean \(t\). We say that \(P_q\) \emph{splits integrally} if it is a product of \(q\) monic linear factors with integer zeros, counted with multiplicity.

\begin{theorem}\label{main}
Let \(q\ge1\) be an integer and \(t\in\R\). Then \(P_q(X;t)\) splits integrally if and only if at least one of the following holds.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item \(t=0\).
\item \(q=1\) and \(t\in\Z\).
\item \(q=2\) and \(t=m(m+1)\) for an integer \(m\ge1\).
\end{enumerate}
In the third case the zeros are \(m^2\) and \((m+1)^2\).
\end{theorem}

Ait-Haddou gave the positive examples and posed the question in 2018 (\href{https://arxiv.org/pdf/1804.09972v1\#page=13}{Remark~16}). In the revised preprint, \href{\ad\#page=15}{Theorem~4.2 and Remark~4.2}, he suggested that these examples might exhaust the list. His quadratic example has largest zero \(M\) a square and parameter \(M-\sqrt M\). Taking \(M=(m+1)^2\) gives the third case above. We prove a uniform obstruction in all higher degrees. In fact, at a positive mean and for \(q\ge3\), at most \(q-2\) zeros can be integers (Theorem~\ref{missing}).

\Hd{Earlier arithmetic results.}
A single integral zero is a different matter. Sol\'e\first{2} excluded even one such zero for \(t=1\) and \(q>1\), whereas \eqref{def} gives \(P_q(1;q)=0\) in every positive degree. The link with generalized Laguerre polynomials is the identity in Ait-Haddou's \href{\ad\#page=15}{(4.11)},
\begin{equation}\label{lag}
           P_q(X;t)=q!\,L_q^{(X-q)}(t),
\end{equation}
obtained by substituting \(\binom Xj=\fall Xj/j!\) in the Laguerre expansion. Here the variable \(X\) occurs in the \emph{parameter} of the Laguerre polynomial.

If all the zeros are integers, then \(t\) is an integer as well, as we show below. Thus each zero \(k\) yields a linear factor of \(L_q^{(k-q)}\) over \(\mathbb Q\). Hajir's cubic parametrization and list of quartic integral points\first{3} already give the exclusions in degrees three and four. In his shifted coordinates \(s=-k\) and \(x=t-k\), the cubic gives \(k=x^3/(3x+2)\), so \(3x+2\) divides \(8\). For positive integral \(t\) this leaves only \((k,t)=(1,3)\). The quartic list yields
\[
              (k,t)=(1,4),\ (2,2),\ (2,6),\ (9,6),\ (27,30).
\]
Neither list supplies a full set of distinct roots at one positive mean. We give an independent argument for both degrees.

For each fixed \(q\ge5\), Hajir and Wong\first{4} proved that \(L_q^{(\alpha)}\) is irreducible over \(\mathbb Q\) for all but finitely many rational \(\alpha\). This leaves finitely many possible \(k\), hence finitely many candidate means in each degree. Das, Dutta, Laishram and Nair\first{5} exclude rational means when \(q\ge5\) and \(0\le k-q\le1000\). We avoid determining the exceptional specializations. We pair the roots in reverse order and independently match them to residue labels. The trace forces the two sets of pair sums to have the same average after centering. The congruences prevent this.

\section{The size of a reflected pair}\label{sec:pair}

Suppose \(P_q\) splits integrally, with zeros \(k_1,\ldots,k_q\). The coefficient of \(X^{q-1}\) and the constant term in \eqref{def} give
\begin{equation}\label{trace}
       \sum_i k_i=qt+\binom q2,\qquad \prod_i k_i=t^q .
\end{equation}
The first identity makes \(t\) rational and the second makes it integral. At \(t=0\) we have \(P_q=\fall Xq\), and \(P_1=X-t\). If \(t<0\), every summand in \eqref{def} is nonnegative at a nonnegative integer, and the constant summand is positive. Thus all \(k_i<0\). For \(q\ge2\) the positive numbers \(-k_i\) would have arithmetic mean \(-t-(q-1)/2\) and geometric mean \(-t\), an impossibility.

Henceforth \(t>0\). For \(X\le0\) all nonzero summands have sign \((-1)^q\), so every real zero is positive. In degree two, \(P_2=(X-t)^2-X\). The larger zero \(k\) exceeds \(t\), so \(u=k-t\) is a positive integer with \(k=u^2\) and \(t=u(u-1)>0\). Setting \(m=u-1\) gives case~3. Conversely, substitution gives the two stated zeros.

For \(q\ge3\) we need a bound uniform in the mean. Write \(\tau(i)=q+1-i\) in the increasing order of the zeros.

\begin{lemma}\label{pair}
At a positive mean every real zero is simple. If the polynomial splits integrally, its zeros in increasing order satisfy
\begin{equation}\label{corridor}
       0\le S_i:=k_i+k_{\tau(i)}-2t\le 2(q-1)
           \qquad(1\le i\le q).
\end{equation}
\end{lemma}

\begin{proof}
Suppress \(t\) in \(P_j\). Multiplying the two series in
\(\sum_{j\ge0}P_j z^j/j!=e^{-tz}(1+z)^X\) gives \eqref{def}. Differentiating in \(z\) and multiplying by \(1+z\) gives
\begin{equation}\label{rec}
 P_{j+1}=(X-t-j)P_j-jtP_{j-1},\qquad P_0=1,\quad P_1=X-t .
\end{equation}
For derivatives in \(X\), put \(W_j=P'_{j+1}P_j-P_{j+1}P'_j\). Then \(W_0=1\) and \(W_j=P_j^2+jtW_{j-1}>0\) on \(\R\). A multiple real zero of \(P_q\) would make \(W_{q-1}\) vanish.

Let \(D=\operatorname{diag}(0,\ldots,q-1)\). Form the symmetric tridiagonal matrix \(A\) with diagonal \(D\) and entries \(A_{j-1,j}=A_{j,j-1}=\sqrt{jt}\) for \(1\le j<q\). By \eqref{rec}, the vector
\[
             \left(\frac{P_j(k_i)}{\sqrt{j!\,t^j}}\right)_{0\le j<q}
\]
has eigenvalue \(\mu_i=k_i-t\) for \(A\). The last row uses \(P_q(k_i)=0\). These \(q\) distinct eigenvalues exhaust the spectrum. Changing the signs of the odd coordinates conjugates \(A\) to \(B=2D-A\).

Set \(i'=\tau(i)\). The spans of the lowest \(i\) eigenvectors of \(A\) and the lowest \(i'\) of \(B\) intersect nontrivially since \(i+i'=q+1\). A unit vector \(v\) in the intersection satisfies
\[
           0\le 2v^{\mathsf T}Dv=v^{\mathsf T}(A+B)v
                  \le\mu_i+\mu_{i'} .
\]
Using instead the eigenvectors with indices at least \(i\) and \(i'\), the dimensions again sum to \(q+1\). A unit vector in this intersection gives \(\mu_i+\mu_{i'}\le2(q-1)\).
\end{proof}

By \eqref{trace}, \(\sum_i S_i=q(q-1)\). For any permutation \(a_1,\ldots,a_q\) of \(0,\ldots,q-1\), the discrepancies
\begin{equation}\label{dis}
             D_i=a_i+a_{\tau(i)}-S_i
             \qquad\text{satisfy}\qquad \sum_i D_i=0.
\end{equation}
We will choose the labels so that all but at most two discrepancies are forced to take the same nonzero value.

\section{An extra power of a prime}\label{sec:prime}

\begin{lemma}\label{prime}
If \(P_q\) splits integrally at a positive mean \(t\), every prime \(p\le q\) divides \(t\). For \(q=4\) we also have \(7\mid t\).
\end{lemma}
\begin{proof}
Work first in \(\F_p[X]\). We have \(P_p=X^p-X-t^p\), since the intermediate binomial coefficients vanish. This polynomial is unchanged under \(X\mapsto X-1\). The identity
\[
             P_{j+1}(X;t)=X P_j(X-1;t)-tP_j(X;t)
\]
follows from Pascal's rule in \eqref{def}. Induction shows that \(P_p\) divides \(P_j\) for every \(j\ge p\). The reduction of \(P_q\) splits over \(\F_p\), but \(P_p\) has no root there unless \(p\mid t\).

For the extra prime in degree four, let \(s\) be the residue of \(t\) modulo \(7\) and let \(A_s\) be the set of zeros of \(P_4(X;s)\) in \(\F_7\). The last column permits repetitions.
\[
\begin{array}{cccc}
\toprule
 s&A_s&P_4(4;s)&\{\prod_{j=1}^4(4-b_j): b_j\in A_s\}\\
\midrule
1&\varnothing&6&\varnothing\\
2&\{2,6\}&1&\{2,5\}\\
3&\{5\}&5&\{1\}\\
4&\{1,5\}&3&\{1,2,4\}\\
5&\varnothing&4&\varnothing\\
6&\{2\}&6&\{2\}\\
\bottomrule
\end{array}
\]
To reproduce the table, start with \(a=X-s\), put \(b=(a-1)a-s\), \(c=(a-2)b-2sa\), and evaluate \((a-3)c-3sb\) by \eqref{rec}. A splitting would put the third entry of a row in its last set. This never happens for \(s\ne0\).
\end{proof}

Fix an odd prime \(p\mid t\) with \(q<2p\), and write \(e=v_p(t)\). Reduction modulo \(p\) gives \(P_q(X;t)\equiv\fall Xq\), so the integers \(0,\ldots,q-1\) already match the roots modulo \(p\). The trace argument needs a modulus larger than \(p^e\).

\begin{lemma}\label{match}
The labels \(0,\ldots,q-1\) can be assigned bijectively to the roots so that
\begin{equation}\label{lift}
                   k_i\equiv a_i\pmod{p^{e+1}}
\end{equation}
except possibly at the label \(q-1\). If \(p=q\), there is no exception.
\end{lemma}
\begin{proof}
Use \(v_p(0)=+\infty\). For \(0\le a<q\), evaluation at \(a\) kills the terms of \eqref{def} with \(j>a\), so
\begin{equation}\label{valuation}
  \sum_i v_p(a-k_i)=v_p(P_q(a;t))\ge(q-a)e .
\end{equation}
The lower bound increases by one if \(p\mid\binom qa a!\), since every term with \(j<a\) already has an extra factor \(t\).

By uniqueness of factorization modulo \(p\), each residue occurs equally often among the roots and labels. Its multiplicity is at most two. If \(a\) occurs alone in its class, only one term on the left of \eqref{valuation} contributes. This gives \eqref{lift} for \(a\le q-2\), and also for \(a=q-1\) when \(p=q\) by the extra factor.

In a class with two labels, write them as \(a,b=a+p\). At \(a\) the two valuations sum to at least \((p+1)e\), so one is at least \(2e\). Assign that root to \(a\). Its difference from \(b\) has valuation exactly one, because \(2e\ge2\) and \(b-a=p\). At \(b\), the extra factor in \eqref{valuation} is available since \(p\mid b!\). The other root thus contributes at least \((q-b)e\), enough whenever \(b\le q-2\).
\end{proof}

\section{The trace contradiction}\label{sec:trace}

\begin{proof}[Proof of Theorem~\ref{main}]
It remains to rule out \(q\ge3\) at positive mean. In \eqref{dis}, both \(S_i\) and the label sum lie in \([0,2(q-1)]\). When \(q=6\), every reflected pair has distinct labels, so its label sum lies in \([1,9]\). Thus
\[
 |D_i|\le L,\qquad
 L=\begin{cases}9& q=6,\\2(q-1)&q\ne6.\end{cases}
\]
Choose an odd prime \(p\mid t\) with \(q<2p\) and
\begin{equation}\label{size}
              2L<p^2,\qquad p=q\quad\text{or}\quad 2L<(q-2)p.
\end{equation}
For \(3\le q\le11\), the following choices work by Lemma~\ref{prime}.
\[
\begin{array}{c|rrrrrrrrr}
 q&3&4&5&6&7&8&9&10&11\\
 p&3&7&5&5&7&7&7&7&11
\end{array}
\]
For \(q\ge12\), Bertrand's postulate gives \(\lfloor q/2\rfloor<p\le 2\lfloor q/2\rfloor\). Then \(p\ge7\), and \(2L=4q-4\le8p-8<p^2\), while \(4q-4<7(q-2)\).

Use the labels of Lemma~\ref{match}. Call \(i\) good if \eqref{lift} holds at both \(i\) and \(\tau(i)\). There are at most two bad indices. At every good index,
\[
         D_i=2t+(a_i-k_i)+(a_{\tau(i)}-k_{\tau(i)})
             \equiv 2t\pmod{p^{e+1}} .
\]
Since \(p\) is odd this residue is nonzero, yet divisible by \(p\). The interval \([-L,L]\) has length less than \(p^{e+1}\) by \eqref{size}. Consequently all good discrepancies are the same integer, of absolute value at least \(p\).

When \(p=q\) every index is good, contradicting \(\sum_iD_i=0\). Otherwise the good discrepancies contribute at least \((q-2)p\) in absolute value, while the bad ones can cancel at most \(2L\). This contradicts \eqref{size} and completes the proof.
\end{proof}

\section{All but one zero determine the parameter}\label{sec:rigid}

The obstruction above also rules out a splitting with just one nonintegral zero. We first work over a field of characteristic zero, with no sign or integrality conditions on the parameters.

\begin{lemma}\label{rigidity}
Let \(q\ge3\). If \(P_q(X;t)\) and \(P_q(X;u)\) have a common factor of degree \(q-1\), then \(t=u\).
\end{lemma}
\begin{proof}
Make the common factor monic. Multiplying each polynomial by the other's remaining linear factor gives
\begin{equation}\label{cross}
             (X-s)P_q(X;t)=(X-r)P_q(X;u)
\end{equation}
for some \(r,s\) in the field. Let \(U\) be the linear change of basis \(\fall Xj\mapsto z^j\). Then \(U(P_j(X;t))=(z-t)^j\) by the binomial theorem. Applying \(U\) to \eqref{rec} gives
\begin{align*}
 U\big((X-s)P_q(X;t)\big)
   &=(z-t)^{q+1}+(t+q-s)(z-t)^q+qt(z-t)^{q-1}\\
   &=(z-t)^{q-1}\big((z-s)(z-t)+qz\big).
\end{align*}
Suppose \(t\ne u\). By \eqref{cross} this expression is divisible by \((z-u)^{q-1}\). Since \(q-1\ge2\), the monic quadratic in parentheses must equal \((z-u)^2\). Substitution of \(z=t\) gives \(qt=(t-u)^2\). Interchanging \(t\) and \(u\) gives \(qu=(t-u)^2\), a contradiction.
\end{proof}

\begin{theorem}\label{missing}
For every \(t>0\) and \(q\ge3\), the polynomial \(P_q(X;t)\) has at most \(q-2\) integer zeros. Equality occurs in degrees three and four.
\end{theorem}
\begin{proof}
Suppose \(q-1\) distinct zeros are integers. For any one of them, say \(k\), the polynomial \((-1)^q P_q(k;T)\) is monic in \(T\) with integer coefficients. Hence \(t\) is an algebraic integer. Every conjugate \(u\) of \(t\) satisfies the same equations at all \(q-1\) integers, so Lemma~\ref{rigidity} gives \(u=t\). By separability \(t\) is rational and hence integral. Now the coefficient of \(X^{q-1}\), as in \eqref{trace}, forces the remaining zero to be an integer, contrary to Theorem~\ref{main}. The examples \(P_3(1;3)=0\) and \(P_4(2;6)=P_4(9;6)=0\) give equality.
\end{proof}

\section{Quadrature and spectral consequences}\label{sec:applications}

\begin{corollary}\label{rule}
Let \(q\ge1\) and \(t>0\). An integer-node formula
\begin{equation}\label{moments}
       \sum_{i=1}^q w_i\fall{x_i}j=t^j\qquad(0\le j<2q),
       \qquad x_i\in\Z,\quad w_i\in\R ,
\end{equation}
exists exactly in the positive cases of Theorem~\ref{main}. Neither distinct nodes nor positive weights need be assumed.
\end{corollary}
\begin{proof}
The Poisson law has factorial moments \(t^j\), by shifting the summation index in its defining series. The falling factorials form a basis, so \eqref{moments} expresses exactness through degree \(2q-1\).

Write \(\Lambda(f)=\sum_i w_i f(x_i)\). By \eqref{def} and the binomial theorem, \(\Lambda(P_0)=1\) and \(\Lambda(P_n)=0\) for \(1\le n<2q\). If \(g\) is a monic product of \(s\) linear factors and \(s\le n\), \(s+n<2q\), then
\[
          \Lambda(gP_n)=
          \begin{cases}0&s<n,\\ n!\,t^n&s=n.\end{cases}
\]
Indeed, applying \eqref{rec} to multiply by \(X-a\) lowers the index by at most one, with coefficient \(jt\) on \(P_{j-1}\) when acting on \(P_j\). Only \(s=n\) consecutive lowerings can reach \(P_0\).

Take \(g_i=\prod_{j\ne i}(X-x_j)\). For \(n=q-1\) we get
\(w_i g_i(x_i)P_{q-1}(x_i)=(q-1)!\,t^{q-1}>0\), so the weights are nonzero and the nodes distinct. For \(n=q\) we get \(P_q(x_i)=0\) for each \(i\). This proves necessity. Conversely, the one-node rule has node \(t\) and weight \(1\). For \(t=m(m+1)\), substitution in \eqref{moments} for \(j=0,1,2,3\) verifies the rule
\[
       (x_1,x_2)=\bigl(m^2,(m+1)^2\bigr),\qquad
       (w_1,w_2)=\frac{1}{2m+1}(m+1,m).\qedhere
\]
\end{proof}

\Hd{Optimal threshold factors.}
For integers \(M\ge n\ge1\), let \(R_{M,n}\) be the largest \(r\ge0\) for which some polynomial of degree at most \(M\) agrees with \(e^x\) through order \(n\) at zero and has all derivatives, including order zero, nonnegative on \([-r,0]\). This is the optimal linear strong stability preserving coefficient, with the degree convention of Ait-Haddou's \href{\ad\#page=7}{Proposition~2.1} and \href{\ad\#page=8}{Corollary~2.1}.\refn{1} Kraaijevanger\first{6} established the square versus nonsquare distinction for order three. To see why integer nodes occur, expand such a polynomial at \(-r\) for \(r>0\) as \(\sum_{k=0}^M b_k(1+x/r)^k\). Its coefficients \(b_k\) are nonnegative, and matching \(e^x\) at zero gives \(\sum_k b_k\fall kj=r^j\) for \(0\le j\le n\). For \(n=2q-1\), the \(M+1\) available nodes outnumber the \(q\) Gaussian nodes. Ait-Haddou's equality criterion singles out exactly the Gaussian case.

Write \(\ell_q^{(\alpha)}\) for the smallest zero of \(L_q^{(\alpha)}\) when \(\alpha>-1\).

\begin{corollary}\label{ssp}
For integers \(q\ge3\) and \(M\ge2q-1\),
\[
             R_{M+1,2q}=R_{M,2q-1}<\ell_q^{(M-q)} .
\]
\end{corollary}
\begin{proof}
The equality is Ait-Haddou's \href{\ad\#page=5}{Theorem~1.3}.\refn{1}
By his \href{\ad\#page=4}{Theorem~1.1} and \href{\ad\#page=14}{Corollary~4.3}, the upper bound \(r=\ell_q^{(M-q)}>0\) is attained exactly when \(P_q(X;r)\) splits integrally. Theorem~\ref{main} rules this out.
\end{proof}

\clearpage
\Hd{Two magnetic counting problems.}
The same Laguerre identity \eqref{lag} has two uses at a fixed positive argument \(t\). It translates the zeros in the Laguerre parameter by an integer, and it converts counting integer values of that parameter into counting integer zeros of \(P_q\).

\begin{corollary}\label{magnetic}
Let \(q\ge1\), and put \(t=Br^2/2\) for a field of strength \(B>0\) and radius \(r>0\). The following conditions are equivalent.
\begin{enumerate}
\item The magnetic Dirichlet Laplacian on the disk has exactly \(qt\) eigenvalues at or below \((2q+1)B\), counted with multiplicity.
\item The compression of arc length measure on the boundary circle to the \(q\)-th planar Landau level, numbered from zero, has nullity \(q\).
\item Either \(q=1\) and \(t\) is an integer, or \(q=2\) and \(t=m(m+1)\) with \(m\) a positive integer.
\end{enumerate}
In particular, for \(q\ge3\) the disk count is strictly less than \(qt\) and the circle nullity is at most \(q-2\).
\end{corollary}
\begin{proof}
Baur's Dirichlet counting theorem\first{7} bounds the count by \(qt\), with equality precisely when the zeros of \(\beta\mapsto L_q^{(\beta)}(t)\) are all integers. By \eqref{lag}, the substitution \(X=\beta+q\) preserves integrality.

For the circle, the compression is the Berezin--Toeplitz operator with quadratic form \(\int_{|z|=r}|u|^2\,ds\) on the Landau eigenspace. Behrndt, Holzmann, Lotoreichik and Raikov\first{8} express its nullity in (5.50)--(5.51) as
\[
       \#\{k\in\Z_{\ge0}:L_q^{(k-q)}(t)=0\}
                =\#\{k\in\Z_{\ge0}:P_q(k;t)=0\}.
\]
This equals \(q\) precisely for integral splitting, since the real zeros are simple and positive. Theorem~\ref{main} gives the list, and Theorem~\ref{missing} gives the improved bound.
\end{proof}

Behrndt et al.\refn{8} give the cases \(q=1,2\) in Remark~3.11. The improvement for \(q\ge3\) also applies to a family of linearly independent planar Landau eigenfunctions at level \(q\) whose common zeros have a finite accumulation point. If the family had \(q-1\) members independent over \(\mathbb C\), Li's common-zero theorem\first{9} applied to those members would make them vanish on a common circle. A magnetic translation moves its center to the origin and preserves linear independence, contradicting the circle bound.

For example, at \(q=4\) and \(Br^2/2=6\) the two integer zeros \(2,9\) account for the entire kernel on the circle. The disk count at \(9B\) is strictly less than \(24\).

\clearpage
\section*{Formal verification}

The \href{\repo}{companion repository} builds with Lean 4.36.0 and a pinned Mathlib revision. The \href{\gold\#L1428-L1438}{original Goldbach statement} quantifies over all real \(t\) and expresses splitting as a polynomial identity indexed by \(\mathrm{Fin}\,q\). The argument of \texttt{charlierPoly} is \(-t\). In the formal proof, divisibility of products replaces valuations at zero. The entries below link to fixed source revisions.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean proof \\
\midrule
Theorem~\ref{main} & \gcode{22-L31}{normalization}, \gcode{1403-L1422}{classification}, \gcode{1428-L1438}{full statement}\\
Parameter reductions & \gcode{909-L938}{root sum}, \gcode{115-L123}{integrality}, \gcode{965-L995}{negative parameters}, \gcode{297-L349}{low degrees and zero}\\
Lemma~\ref{pair} & \gcode{195-L220}{recurrence}, \gcode{222-L290}{simplicity and positivity}, \gcode{1003-L1078}{sign change}\\
 & \gcode{1119-L1198}{eigenvectors}, \gcode{1212-L1315}{comparison}, \gcode{1322-L1365}{paired roots}\\
Lemma~\ref{prime} & \gcode{128-L193}{prime divisors}, \gcode{799-L856}{degree four}\\
Lemma~\ref{match} & \gcode{454-L468}{residue counts}, \gcode{501-L564}{local divisibility}, \gcode{570-L602}{matching}\\
Section~\ref{sec:trace} & \gcode{860-L876}{choice of prime}, \gcode{621-L645}{bounds}, \gcode{654-L704}{imbalance}, \gcode{706-L790}{trace obstruction}\\
 & \gcode{880-L900}{arithmetic assembly}, \gcode{1374-L1399}{exclusion}\\
Lemma~\ref{rigidity} & \pcode{Rigidity}{27-L58}{basis change}, \pcode{Rigidity}{60-L93}{double root and rigidity}\\
Theorem~\ref{missing} & \pcode{Rigidity}{97-L120}{algebraic integrality}, \pcode{Rigidity}{123-L189}{Galois descent}\\
 & \pcode{Rigidity}{193-L223}{two missing zeros}, \pcode{Rigidity}{226-L228}{sharp examples}\\
Corollary~\ref{rule} & \pcode{Quadrature}{8-L75}{moments and recurrence}, \pcode{Quadrature}{80-L101}{node polynomial}\\
 & \pcode{Quadrature}{104-L117}{explicit rules}, \pcode{Quadrature}{120-L130}{equivalence}\\
Corollary~\ref{ssp} & \pcode{Applications}{13-L19}{strictness}, \pcode{Counts}{16-L20}{adjacent orders}\\
Corollary~\ref{magnetic} & \pcode{Applications}{65-L79}{Laguerre identity}, \pcode{Applications}{82-L107}{translation and disk criterion}\\
 & \pcode{Applications}{110-L115}{circle identity}, \pcode{Applications}{23-L47}{index criterion}, \pcode{Applications}{51-L58}{index bound}\\
 & \pcode{Rigidity}{193-L223}{two missing zeros}, \pcode{Counts}{23-L45}{finite mode set}, \pcode{Counts}{48-L65}{exact count criterion}\\
 & \pcode{Counts}{69-L84}{combined bounds}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/2256b64d1c6475185586228de0d05ad99de99207/lean/Conjectures/PaperProblems/LandauCommonZeroRigidity.lean\#L19-L40}{common-zero theorem}\\
\bottomrule
\end{tabular}
\end{center}
Lean verifies the finite moment formulation \eqref{moments} and the algebraic deductions in Corollaries~\ref{ssp} and~\ref{magnetic}. The numerical and spectral criteria enter as explicit hypotheses. The proof of the circle bound counts the entire set of nonnegative integer indices. The link to Li's earlier theorem refers to its entire-function formulation. The \href{\git/Audit.lean\#L8-L28}{axiom audit} allows only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The author contributed the original classification to Our Goldbach Community on 29 December 2026. A \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/482fb9a45a27151a53c2469419cdde9bf3ce5aeb/lean/Conjectures/PaperProblems/CharlierJacobiTerminalWeight.lean\#L2833-L2848}{later extension} in the same archive allows a free last off-diagonal weight. The argument in Section~\ref{sec:rigid} uses the ordinary recurrence and is included in the companion repository.

\paragraph{Acknowledgments.}
I thank \href{https://www.goldbach.tech/}{Our Goldbach Community} for the research platform and proof verification infrastructure, and the Lean and Mathlib contributors for the formalization tools. Rachid Ait-Haddou posed the question and identified the positive examples in terms of Charlier zeros.

\paragraph{Use of AI.}
OpenAI models working in Codex developed the arguments and Lean proofs, searched the literature and drafted the manuscript. Separate AI agents reviewed the mathematics, references and formalization.

\clearpage
\section*{References}
\begingroup
\small
\begin{list}{}{\setlength{\leftmargin}{2.15em}\setlength{\labelwidth}{1.70em}\setlength{\labelsep}{.45em}\setlength{\itemsep}{.48em}\setlength{\parsep}{0pt}}
\entry{1}{R.~Ait-Haddou. \href{https://doi.org/10.1007/s10915-021-01582-0}{Computation of optimal linear strong stability preserving methods via adaptive spectral transformations of Poisson--Charlier measures}. \emph{J. Sci. Comput.} \textbf{88} (2021), article 66. Numbering follows \href{\ad}{arXiv:1804.09972v2} (2020). The original question appears in \href{https://arxiv.org/pdf/1804.09972v1\#page=13}{v1} (2018), Remark~16.}
\entry{2}{P.~Sol\'e. \href{https://doi.org/10.1007/s10801-022-01169-4}{The covering radius of permutation designs}. \emph{J. Algebraic Combin.} \textbf{57} (2023), 305--311. \href{https://arxiv.org/pdf/2108.04275\#page=5}{Preprint, Lemma~4}.}
\entry{3}{F.~Hajir. \href{https://doi.org/10.4153/CJM-2009-031-6}{Algebraic properties of a family of generalized Laguerre polynomials}. \emph{Canad. J. Math.} \textbf{61} (2009), 583--603. \href{https://arxiv.org/pdf/math/0406307\#page=14}{Preprint, proof of Theorem~6.3}.}
\entry{4}{F.~Hajir and S.~Wong. \href{https://doi.org/10.5802/aif.2208}{Specializations of one-parameter families of polynomials}. \emph{Ann. Inst. Fourier} \textbf{56} (2006), 1127--1163. \href{https://www.numdam.org/item/10.5802/aif.2208.pdf\#page=4}{Theorem~1(a)}.}
\entry{5}{D.~T. Das, S.~Dutta, S.~Laishram and S.~G. Nair. \href{https://arxiv.org/pdf/2610.10614v1\#page=2}{Irreducibility of generalised Laguerre polynomials for large integer parameters}. arXiv:2610.10614v1 (2026), Theorem~1.1.}
\entry{6}{J.~F.~B.~M. Kraaijevanger. \href{https://doi.org/10.1007/BF01389477}{Absolute monotonicity of polynomials occurring in the numerical solution of initial value problems}. \emph{Numer. Math.} \textbf{48} (1986), 303--322, Theorem~5.2.}
\entry{7}{M.~Baur. \href{https://arxiv.org/pdf/2611.38739v2\#page=4}{Exact eigenvalue counts for the disk}. arXiv:2611.38739v2 (2026), Theorem~1.3.}
\entry{8}{J.~Behrndt, M.~Holzmann, V.~Lotoreichik and G.~Raikov. \href{https://doi.org/10.4171/JST/422}{The fate of Landau levels under \(\delta\)-interactions}. \emph{J. Spectr. Theory} \textbf{12} (2022), 1203--1234. See \href{https://ems.press/content/serial-article-files/33894\#page=12}{Remark~3.11} and \href{https://ems.press/content/serial-article-files/33894\#page=26}{(5.50)--(5.51)}.}
\entry{9}{Z.~Li. \href{https://hexagonmath.org/2612.11730v1}{Common zeros of planar Landau eigenfunctions}. Hexagon 2612.11730v1 (2026), Theorem~1.1.}
\end{list}
\endgroup
\end{document}